\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\title{One-cycle groups of local threefolds with finite residue field are finite, with unbounded ranks in unramified towers}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max\\
\small GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{11 December 2026}
\hypersetup{pdftitle={One-cycle groups of local threefolds with finite residue field are finite, with unbounded ranks in unramified towers},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort max; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\begin{document}
\maketitle
\begin{abstract}
Let \(R\) be an excellent equidimensional three-dimensional local
ring with finite residue field and regular punctured spectrum. Its
integral Chow group of one-cycles is finite, including in mixed
characteristic and without henselianity. For a cone over a smooth
projective surface, conormal residues surject from the cokernel of
henselization onto the dual space of negatively twisted one-forms,
over every field of positive characteristic. For each prime \(p\)
we give one algebraic threefold germ over a finite field \(k_0\)
for which henselization adds a finite \(p\)-group surjecting onto \((k,+)^w\),
\(w>0\), over every finite extension \(k/k_0\). Its \(p\)-rank
therefore grows at least linearly with the extension degree.
The quotients commute with field restriction and trace. The
inverse limit along the unramified \(\Z_p\)-tower over \(k_0\), with
Galois group \(\Gamma\), consequently has a quotient free of rank
\(w[k_0:\F_p]\) over the completed group algebra \(\F_p[[\Gamma]]\). The
finiteness proof combines blowup descent of Kerz, Strunk and
Tamme, the cyclotomic trace and bounded-exponent theorems of
Geisser and Hesselholt, and the proper-scheme finiteness theorem
of Dundas and Morrow.
The lower bound comes from conormal residues on a cone over a
Tango--Raynaud surface of Mukai.
The question comes from Grothendieck's local Lefschetz questions.
Cossart and Piltant's resolution supplies the regular model, S.~Saito's
finiteness theorem for local surfaces gives torsion, Kurano's cone
comparison identifies the ordinary group, and the integral normal
bases of Loeffler and Zerbes give the Iwasawa quotient.
\end{abstract}

\section{Finite groups and their growth}
Grothendieck's local Lefschetz questions concern cycles on a
punctured local scheme \cite[cote 14, folios 105--108]{Groth}.
We use the dimension function \(\dim(R/\mathfrak p)\) on a
local domain. On a threefold the localization sequence
identifies \(\CH_1(\Spec R)\) with the codimension-two Chow
group of its puncture; the closed point supports no one-cycle.

\begin{theorem}\label{finite}
Let \(R\) be an excellent equidimensional local ring of dimension three,
with finite residue field and regular punctured spectrum \(X\).
The integral group \(\CH_1(\Spec R)=\CH^2(X)\) is finite.
For every regular proper birational model of the reduction, \(Z\to\Spec R\),
that is an isomorphism over \(X\), the group \(K_0(Z)\) of
perfect complexes is finitely generated. Restriction, followed by
componentwise rank and determinant, maps \(G_0(R)\) onto
\(\Z^{\pi_0(X)}\oplus\Pic(X)\) with finite kernel. In particular
\(G_0(R)\) and \(\Pic(X)\) are finitely generated.
\end{theorem}

\begin{theorem}\label{tower}
For each \(p\) there is a fixed geometrically normal affine
threefold with an isolated vertex over a finite field \(k_0\) of
characteristic \(p\), and a nonzero finite-dimensional \(k_0\)-space
\(W\), with the following property. For every field extension
\(k/k_0\), let \(A_k\) denote the local ring at the vertex after
extension of constants, and \(A_k^h\) its henselization. There
is a split injection \(\CH_1(A_k)\to\CH_1(A_k^h)\), and a surjection
\[
  \operatorname{coker}\bigl(\CH_1(A_k)\longrightarrow
              \CH_1(A_k^h)\bigr)\longrightarrow W^\vee\otimes_{k_0}k .
\]
The cokernel is killed by a power of \(p\), possibly depending on
\(k\). The splitting commutes with extension of constants and with
proper pushforward for every finite extension. The displayed map
commutes with restriction and intertwines finite separable
pushforward with the field trace. If \(k\) is finite, the two
Chow groups are finite and the \(p\)-rank of their cokernel is
at least \(\dim(W)[k:\F_p]\).
\end{theorem}
More generally, let \(V/k\) be any smooth geometrically integral
projective surface over a field of characteristic \(p>0\), let
\(L\) be ample, and take the ordinary and henselian vertex-local
rings of its full section cone. The ordinary group splits off.
Its complement is bounded \(p\)-primary and admits a natural
surjection onto \(H^0(V,\Omega^1_{V/k}\otimes L^{-1})^\vee\),
with the same restriction and trace laws. In particular the
base field need not supply rational points supporting the residues.

\begin{corollary}\label{iw}
Let \(k_0\) be finite, \(f=[k_0:\F_p]\), and let \(k_n/k_0\) be
the extension of degree \(p^n\). Write \(Q_n\) for the cokernel of
henselization for the same surface cone over \(k_n\),
\(\Gamma=\operatorname{Gal}(\bigcup k_n/k_0)\), and
\(w=h^0(V,\Omega^1_V\otimes L^{-1})\). The compact group
\(\varprojlim_n Q_n\), with pushforward transition maps, has
a continuous \(\Gamma\)-equivariant quotient isomorphic to
\(\F_p[[\Gamma]]^{fw}\). For the cones in
Theorem~\ref{tower} this rank is positive.
\end{corollary}
We write \(\CH_1(A)\) for \(\CH_1(\Spec A)\); the \(p\)-rank of
a finite abelian group \(G\) is \(\dim_{\F_p}(G/pG)\), which
also equals \(\dim_{\F_p}G[p]\). Thus the dimension and the
equations of the singularity can be fixed while the groups grow.
The group on the right of Theorem~\ref{tower} over
\(\overline{\F}_p\) is infinite of exponent \(p\). Only the \(p\)-primary part can grow
in this way: over every finite \'etale local extension the
prime-to-\(p\) part of the one-cycle group has order bounded
independently of the extension, also for residue fields algebraic
over \(\F_p\), by \emph{Uniform bounds for one-cycles on local
threefolds over locally finite fields}.

S.~Saito's finite class groups of local surfaces control divisor
classes on the two-dimensional quotients. Kurano's cone comparison,
with Kei-ichi Watanabe's vertex argument, identifies the ordinary
group before henselization. The trace-compatible integral normal
bases of Loeffler and Zerbes for odd primes, and their unramified
argument at two, identify the resulting inverse limit of additive
residue fields.

\section{Perfect complexes on proper surfaces over finite rings}
Let \(A\) be a finite Artinian local ring of residue characteristic
\(p\). We use nonconnective \(K\)-theory. A Milnor square of rings
is the pullback square for a map \(T\to T'\) identifying an
ideal \(I\) with an ideal of \(T'\) and the two quotient maps
modulo \(I\).

\begin{lemma}\label{trace}
Let \(Y\) be proper over \(A\). For a closed subscheme defined
by a nilpotent ideal, all relative \(K_n\), \(n\ge0\), are
finite \(p\)-groups. The same holds for the bi-relative groups
of a square that is a Milnor square on affine opens of \(Y\),
provided the other schemes are finite over \(Y\). The bi-relative
spectrum is the total homotopy fibre of the square.
\end{lemma}
The trace compares the error of excision with finite stages of
topological cyclic homology. Properness makes each stage finite.
\begin{proof}
On affines, Geisser and Hesselholt prove both bounded \(p\)-exponent
and a pro-isomorphism from each constant relative or bi-relative
group to the corresponding \(p\)-typical cyclotomic trace system
\(\{\mathrm{TC}^b_n(-;p)\}_b\), since \(p\) is nilpotent in
the rings \cite[Ths.~A--D, pp.~29--30]{GH}. These statements
extend to the scheme square. Its finite maps take affine preimages
of affines, and the separated schemes admit finite affine covers
with affine intersections. The two-open Mayer--Vietoris sequence,
inducted on the cover and its intersections, proves the assertion
by exactness in pro-abelian groups. At each fixed degree it uses
finitely many groups, each of bounded exponent. Here \(K\) and
the finite cyclotomic stages satisfy Zariski descent
\cite[Th.~8.1, p.~367]{TT}, \cite[\S5, before Lem.~5.1]{DM}.

For every proper \(T/A\), the group \(\mathrm{TR}^b_j(T;p)\)
is a finitely generated \(W_b(A)\)-module for \(j\ge0\)
by Dundas and Morrow \cite[Cor.~5.9]{DM}. A finite ring is
noetherian and \(F\)-finite modulo \(p\), and its finite-length
Witt vectors form a finite ring. Thus these groups are finite.
The fibre sequence of restriction minus Frobenius from
\(\mathrm{TR}^b\) to \(\mathrm{TR}^{b-1}\) gives finiteness
of each \(\mathrm{TC}^b_n\), \(n\ge0\). Taking the relative
or total fibre of the proper schemes again uses finitely many
groups in nonnegative degrees. An injective map from a constant
pro-group to this tower is injective at a finite level: the
kernels form a pro-zero system of subgroups with inclusion
maps. That finite level bounds the size of the relative
group, proving the lemma. Properness is used after descent.
On the affine dual-number line the units \(1+\epsilon\F_p[t]\)
already give an infinite group in relative degree one.
\end{proof}

\begin{proposition}\label{surface}
Let \(Y\) be proper over \(A\), of dimension at most two.
Then \(K_0(Y)\) is finitely generated.
\end{proposition}
One can now normalize a reduced surface. The two errors are
supported on proper curves and points, where positive \(K\)-groups
are finite.
\begin{proof}
Lemma~\ref{trace} reduces the assertion to a reduced scheme
over the finite residue field. For a finite scheme \(K_0\)
is a finite sum of copies of \(\Z\) and positive \(K\)-groups
are finite by Quillen's finite-field theorem
\cite[Th.~8]{QuillenFinite} and Lemma~\ref{trace}.

For a smooth projective curve \(C\), rank and determinant identify
\(K_0(C)\) with \(\Z\oplus\Pic(C)\) on each component, a finitely
generated group. The positive \(K\)-groups of every proper
reduced curve are finite by Morrow's extension of the
Harder--Soul\'e theorem \cite[Th.~3.6]{MorrowCurves}. Its
finite normalization and the two conductor schemes give finite
generation of \(K_0\) for any reduced projective curve: the
coordinate rings form a Milnor square, and both conductor
schemes have dimension zero. In the exact sequence of the
homotopy pullback the only other group needed to bound the
kernel is \(K_1\) of the upper conductor scheme. The error
between that pullback and the actual \(K\)-theory has finite
\(K_0\) by Lemma~\ref{trace}. Adding nilpotents to a proper
curve preserves finite generation of \(K_0\) and finiteness
of \(K_1\) by the same lemma.

If \(Y\) is a smooth projective surface, rank, \(\Pic\) and
\(\CH_0\) surject onto the successive quotients of the support
filtration of \(K_0\). The Picard group is finitely generated:
its N\'eron--Severi group over the algebraic closure is finitely
generated, its Picard variety has finite rational points, and
line-bundle classes inject into the rational Picard group.
The degree-zero part of \(\CH_0\) is finite by Kato and Saito
\cite[Th.~1]{KS}. One applies their theorem over the finite
field of constants of each integral component. Morrow also gives
the finite degree-zero Levine--Weibel group for an integral
projective surface regular in codimension one
\cite[Rem.~2.8]{MorrowSurfaces}. For normal projective surfaces
Krishna's identification of this cycle group with the
rank-and-determinant kernel, and his degree-zero class field
theorem, already imply finite generation of perfect \(K_0\)
\cite[Prop.~3.1(1), Th.~1.2]{Krishna}. This includes normal proper surfaces: Artin's projectivity
criterion over the algebraic closure of a finite field
\cite[Cor.~2.11]{Artin} gives an ample bundle, and tensoring its
conjugates over a finite field of definition descends an ample
bundle. The conductor curves on nonnormal surfaces and the
nilpotents over the finite Artinian base require further terms.

For a normal integral proper surface take Chow's projective
modification, normalize its dominating component and apply Lipman's resolution
theorem to the resulting projective surface \cite[Tags 0200 and 0BGP]{Stacks}.
This gives a smooth projective \(\widetilde Y\) proper and birational
over \(Y\). It is an isomorphism outside a finite set \(P\).
Indeed positive-dimensional fibres cannot dominate a curve on the
surface, and proper quasi-finiteness and normality give an
isomorphism on their complement. Its reduced exceptional curves are denoted by \(E\).
In the blowup-descent sequence of Kerz, Strunk and Tamme
\cite[Th.~A and (1.6)]{KST}, the kernel of
\[
   K_0(Y)\longrightarrow K_0(\widetilde Y)\oplus
                                      \Z^{\pi_0(P)}
\]
is the image of the pro-group of \(K_1\)'s of the thickened
exceptional fibres. Indeed the \(K_0\)'s of the thickenings of
\(P\) are the constant rank group. Each thickened exceptional
fibre is projective of dimension at most one; its \(K_1\) is
finite by the curve case. A pro-epimorphism from a tower to a
constant group is surjective at a representing stage: the
cokernels at later stages map onto that stage's cokernel.
Thus the displayed kernel is finite.

Finally take the finite normalization of any reduced proper
surface. The normalization is a disjoint union of normal schemes
of dimension at most two. The conductor schemes on both sides
have dimension at most one, since normalization is an isomorphism
at all generic points. The resulting Milnor square, the already
proved finiteness of \(K_1\) of its upper conductor and finite
generation of \(K_0\) on the other members give the assertion,
again using Lemma~\ref{trace} for its \(K_0\)-error.
\end{proof}

\section{Finite detection on a threefold}
The rank group of a local ring agrees with that of every infinitesimal
neighbourhood of its closed point. In the blowup sequence this detects
the whole \(K_0\) of the model on one proper surface. To pass from
finite generation to finiteness we use S. Saito's local surface
class field theorem on a surface through each curve.
\begin{proof}[Proof of Theorem~\ref{finite}]
A regular projective model of the reduction, \(Z\), isomorphic over
the regular puncture exists by Cossart and Piltant
\cite[Th.~1.1 and the affine-cover clause]{CP}. For the assertion about an arbitrary regular proper model use
that model as \(Z\). Put \(T_b=Z\times_R R/\mathfrak m^b\).
The same abstract
blowup sequence now gives a pro-exact segment
\[
       \Z\longrightarrow K_0(Z)\oplus\Z
                        \longrightarrow\{K_0(T_b)\}_b .
\]
Here both local rank groups are constant and the first map
is \(u\mapsto(u[\OO_Z],u)\). Its quotient is \(K_0(Z)\).
Thus \(K_0(Z)\) injects as a pro-group and hence into a single
\(K_0(T_b)\) by the kernel argument of Lemma~\ref{trace}.
Finite length over \(R\) makes \(R/\mathfrak m^b\) finite
as a set, and the closed fibre of a proper birational threefold model
has dimension at most two and is proper. Proposition~\ref{surface} proves
the asserted finite generation. The proof uses injectivity of
finite detection. Reduction has no effect on the puncture or its
cycles. Even if the resolution has several components, the rank
class from the local base still maps diagonally with second
coordinate one.
The surjective comparison available for a henselian base is used
in \emph{Frobenius lifts exceptional Chow classes and plane cones
have unbounded divisor torsion}.

On this regular threefold \(G_0(Z)=K_0(Z)\), and integrally
\(\CH^2(Z)=F^2G_0(Z)/F^3G_0(Z)\). In Quillen's coniveau
sequence \cite[\S7, Th.~5.4 and (5.5)]{QuillenG}, the divisor
boundary gives the diagonal \(E_2^{2,-2}=\CH^2(Z)\). Along a curve
in a singular surface this boundary is computed on the surface's
finite normalization, with the branch valuations and residue degrees.
The only possible incoming differential comes from rational
units having zero divisor, hence from global units by normality.
They lift to \(K_1(Z)\) as automorphisms of \(\OO_Z\), so that
differential vanishes. All outgoing differentials and higher
incoming terms lie outside the dimension range. Localization
therefore makes \(\CH^2(X)\) finitely generated.

To prove torsion, first consider an excellent normal local
surface with finite residue field. S.~Saito proved finiteness
of the punctured Picard group of such a henselian surface
\cite[Prop.~(7.1), p.~402 and Th.~(0.11), p.~381]{SSaito}.
Faithful flatness injects the original class group into that of its
henselization: reflexive powers commute with flat base change and
a rank-one module that becomes free descends to an invertible,
hence free, module on the local ring. In particular Saito's theorem
gives finiteness on the surface without a henselian hypothesis.
There is also a geometric proof of torsion. Complete its strict
henselization. This is a complete normal surface over an
algebraic closure of a finite residue field in the sense that
its \emph{residue field} is that algebraic closure. G\"ohner's
theorem gives torsion of its divisor class group, also in
mixed characteristic \cite[Th.~4.4 and Cor.~4.5, pp.~425--426]{Goehner};
see also Huneke, McDermott and Monsky \cite[Lem.~2.1, Rem.~2.3]{HMM}.
The extension is faithfully flat and regular by excellence.
Reflexive powers commute with this flat base change and freeness
of a reflexive power descends to an invertible, hence free, module
on the local ring.

For a curve on the threefold, choose a three-dimensional component
containing it; every component has that dimension. A saturated chain
from its generic point to the curve contains a height-one prime
immediately below the curve, by catenarity. This gives an integral
local surface through it. Its
finite normalization is semilocal with finite residue fields. A
positive multiple of a prime over this curve is Cartier at all
maximal ideals, and an invertible module on a semilocal ring is
free. Finite pushforward therefore kills a positive multiple
of the original curve. This proves torsion class by class.
A finitely generated torsion group is finite.

Localization gives \(K_0(Z)=G_0(Z)\twoheadrightarrow G_0(X)=K_0(X)\).
The puncture is regular of dimension two. Its support filtration
has rank and determinant in degrees zero and one and \(\CH^2(X)\)
in degree two, by the same coniveau calculation. Indeed closure
of a prime divisor gives its line bundle in the first graded
piece, and a global unit has zero divisor. Line bundles and the
trivial bundles on the connected components realize every pair
of rank and determinant. The kernel is therefore finite. Finally
\(\Z[k]\to G_0(R)\to G_0(X)\to0\) is exact. On an integral local
curve through the closed point choose a nonzero parameter \(u\).
Multiplication by \(u\) on its structure sheaf gives
\(\operatorname{length}(\OO_C/u)[k]=0\) in \(G_0(R)\).
Thus restriction has finite kernel as well.
\end{proof}

Alternatively finite detection on a surface resolution injects
\(K_0\) into that of a proper thickened curve over a finite
Artinian local ring, giving finite generation before the geometric
torsion argument. More generally on an excellent local scheme of dimension at
most three with finite residue field and regular puncture,
\(\CH_1\) is the direct sum of a finite group and one copy of
\(\Z\) for each one-dimensional irreducible component. Indeed
the punctures of the reduced irreducible components are disjoint.
Use the inherited dimension function on each; a one-dimensional
component contributes its generic cycle with no relations.

\section{The quotient created by henselization}
The ordinary group is generated by radial curves on the cone.
Henselization separates transverse curves through the same point
of the exceptional surface. Their difference pairs with a twisted
one-form by evaluation on their tangent difference. Mukai's surfaces
ensure that this pairing has a nonzero target.
\begin{proof}[Proof of Theorem~\ref{tower}]
Mukai constructs a smooth projective Tango--Raynaud surface
\(V/\overline{\F}_p\) with an ample divisor \(D\) and
a nowhere-zero section of \(\Omega^1_V(-pD)\)
\cite[Prop.~2.3 and \S2.4]{Mukai}. Put \(L=\OO_V(pD)\).
The surface, line bundle and their finitely many defining data
descend to a finite field \(k_0\). Write
\(W=H^0(V,\Omega^1_V\otimes L^{-1})\) over that field.
Its dimension is positive and commutes with field extension.
Enlargements of \(k_0\) made below are finite.

Take the full section cone of \((V,L)\) at its vertex.
The section ring is geometrically normal by its description
as the intersection of the valuation rings given by the prime
divisors on the normal base, with the nonnegative grading. A
sufficiently high Veronese is normally generated. Evaluation
contracts the total space of \(L^{-1}\) properly onto the cone:
the map to the total line bundle of that Veronese is finite
on fibres by taking the corresponding power, and the Veronese
contraction is projective. Off the zero section the contraction
is an isomorphism, as localization at a homogeneous section
recovers all integer degrees after clearing its powers. The
puncture is therefore geometrically regular.

For the general assertion let \(\bar k\) be an algebraic closure
of the given ground field. Work first over \(\bar k\) and base
change the negative line bundle to the strictly henselian vertex, writing
\(Z\) for the resulting proper regular model, \(X=Z-V\) and
\(\pi:Z\to V\) for the projection. The split restriction
\(\Omega^1_{Z/\bar k}|_V=\Omega^1_V\oplus L\) gives a map
\[
 \rho:\CH^2(Z)\longrightarrow H^2(V,\Omega^1_V\otimes L)
                           =H^0(V_{\bar k},\Omega^1_{V_{\bar k}/\bar k}
                               \otimes L^{-1})^\vee .
\]
Explicitly apply \(d\log\) in the integral Milnor--Bloch
formula \cite[Ths.~7.1, 7.5]{Kerz}, restrict the two-forms
by tensor product, and project to the component with one
conormal factor. The final identification is Serre duality.
The formula can be applied on smooth pointed \'etale
neighbourhoods and then on their limit. For a cycle supported
on \(V\), the zero-section formula on the global line bundle
followed by flat base change gives
\(i_*\beta=\pi^*(-c_1(L)\beta)\). Its differential class is
horizontal. Consequently \(\rho\) factors through \(\CH^2(X)\).

Choose \(x\in V(\bar k)\), a local frame of \(L\) and \'etale
coordinates \(s_1,s_2\) centered at \(x\). With \(t\) the
fibre coordinate, take the branch \(D_a\) with equations
\(s_i=a_i t\). On the algebraic model it is regular at \(x\),
\'etale over the \(t\)-line there. The closure of its component
meets the zero section finitely and contracts isomorphically
off the zero section, so it is proper and quasi-finite over
its image. After henselization the finite algebra splits off
the local factor at \(x\). This gives an actual closed regular
curve on the henselian model meeting \(V\) only in \(x\).

In cohomology with supports, the product of the two principal
divisor symbols maps to
\[
 \frac{(ds_1-a_1dt)\wedge(ds_2-a_2dt)}
                    {(s_1-a_1t)(s_2-a_2t)} .
\]
Its successive tame residues have coefficient one, also at
\(p=2\) \cite[\S\S3--4, (22), (24)]{Braunling}. Specialize
at \(t=0\), subtract \(D_0\), and pair the term with one
\(dt\) against \(\omega\in W\). The residue of
\(ds_1\wedge ds_2/(s_1s_2)\) is one; with a fixed common
sign this gives \(\rho(D_a-D_0)(\omega)=\omega_x(a)\), with
the chosen line-bundle frame supplying the scalar.

The functional is defined over \(k\) itself. If \(k\) is infinite
apply the same construction using relative forms over \(k\):
every residue field contains \(k\), so Kerz's size hypothesis
in Theorem~7.1 holds, including for imperfect \(k\). On the
smooth algebraic stages the construction commutes with extension
of scalars by flat pullback of cycles, naturality of \(d\log\),
and coherent base change and trace on the smooth proper surface.
If \(k\) is finite, take the geometric functional of the pulled-back
cycle. Galois invariance puts it in the dual \(k\)-space, since
finite fields are perfect. This definition agrees after extending
to an infinite field, as one sees over a common algebraic closure.
For a finite separable extension the pullback of a pushforward
over an algebraic closure is the sum of the conjugate cycles.
Consequently their residues add by the field trace.

To see surjectivity over the original \(k\), take a nonzero
twisted form \(\omega\). Its nonvanishing open contains a closed
point \(x\) of finite separable residue field \(k'/k\): a smooth
open admits an \'etale map to affine space, whose separable closed
points are dense, and \'etale residue extensions are separable.
Frame \(L\) and choose \(a\) with \(\omega_x(a)\ne0\).
Over \(k'\) the point is rational and the two transverse branches
for \(ca\) and zero give the functional \(c\,\operatorname{ev}_{x,a}\)
for every \(c\in k'\). Push them down to \(k\). The resulting
functionals span a \(k\)-linear subspace of the image, since
their scalar multiples are obtained by changing \(c\).
The trace pairing on \(k'\) is nondegenerate, so some such
functional does not annihilate \(\omega\). The annihilator of
this subspace is zero and the space of forms is finite-dimensional.
This proves surjectivity without extending the field of definition.

For clarity, the ordinary-to-henselian map splits on any full
cone over a smooth geometrically integral projective surface over
a field of characteristic \(p\), for any ample \(L\).
Every cycle on the ordinary vertex-local puncture lifts by
closure to the global punctured cone. Projection from the latter
identifies its Chow group with \(H=\CH_0(V)/c_1(L)\CH_1(V)\)
by line-bundle homotopy invariance and localization. For either
local puncture define specialization to \(H\) by lifting a curve
to the regular proper model and intersecting with \(V\).
Different lifts differ by an exceptional cycle, whose
self-intersection belongs to \(c_1(L)\CH_1(V)\). Pullback of a
radial class is a section by the identity on the zero section.
These operations commute with localization and pointed \'etale
base change. Thus the ordinary group is \(H\) and its pullback
into the henselian group splits. The integral equality between
the Chow groups of the graded ring and its ordinary vertex local
ring is Kurano's Lemma~(4.1), explicitly without a degree-one
generation assumption \cite[Lem.~(4.1), (4.2)--(4.3), p.~130]{Kurano}.
Kurano credits K.-i. Watanabe for the homogeneous divisor argument
completing his proof on p.~132. The intersection retraction above
also applies on the henselian side.

The complementary summand is bounded \(p\)-primary. A lift of a
class in it can be adjusted by an exceptional cycle to have zero
intersection in \(\CH_0(V)\). Represent that lift by a sum of
integral curves, with perfect structure-sheaf sum \(v\in K_0(Z)\).
The restriction of \(v\) to \(V\) equals the point-sheaf class
of the intersection. For a curve outside \(V\) this follows
from intersection lengths. For a curve on \(V\), restriction
gives multiplication by \(1-[L]\) on its structure sheaf.
The determinant on an integral projective curve, or subtraction of
two high effective divisors representing \(L\), gives the point
class of \(-c_1(L)\) on that curve. This calculation works over
a finite field too: choose the two high sections nonzero at the
singular points by prescribing their values on that finite scheme.
Thus \(v|_V=0\). Finite detection embeds \(K_0(Z)\) at a
thickening \(T_b\), and the relative group \(K_0(T_b,V)\) has
bounded \(p\)-exponent by Geisser--Hesselholt's Theorem A
\cite[Th.~A, p.~29]{GH} and
finite affine descent. The integral coniveau isomorphism in
codimension two sends the lift to the graded class of \(v\);
this proves the bound over every field of characteristic \(p\).
The split maps are given by pullback, intersection and proper
pushforward, hence commute with extension of constants. For a finite
extension \(k'/k\), the base change of the vertex henselization is
finite local over the henselian ring, hence henselian, and is the
base change of its pointed \'etale neighbourhoods. Its residue
field is \(k'\), so it identifies with the new vertex henselization.
Proper pushforward commutes with the refined intersection also for
inseparable extensions. This proves transfer compatibility of the
splitting over every finite extension.

Radial cycles have horizontal differential class, so their
geometric residue is zero. This proves surjectivity on
the required cokernel. In particular, for a finite separable
constant extension \(k'/k\), writing \(Q_k\) for this cokernel,
the diagram
\[
 \begin{array}{ccc}
 Q_{k'}&\xrightarrow{\ \rho_{k'}\ }& W^\vee\otimes k'\\
 \big\downarrow{\scriptstyle\mathrm{pushforward}}&&
 \big\downarrow{\scriptstyle 1\otimes\mathrm{Tr}_{k'/k}}\\
 Q_k&\xrightarrow{\ \rho_k\ }& W^\vee\otimes k
 \end{array}
\]
has surjective rows. Over finite \(k\) these are quotients of
finite groups by Theorem~\ref{finite}. Reduction modulo \(p\)
gives the claimed rank bound.
\end{proof}

Loeffler and Zerbes prove trace-compatible integral normal bases
for the unramified tower \cite[Prop.~3.2 and proof, pp.~9--10]{LZ}.
Their article takes \(p\) odd. The unramified normal-basis
argument in their proof also works at two. Reduction on the Witt
lift gives the free module on the residue fields. The following
field calculation at every prime identifies its Chow quotient
and transition maps.
\begin{proof}[Proof of Corollary~\ref{iw}]
Let \(W=H^0(V,\Omega^1_{V/k_0}\otimes L^{-1})\). The groups
\(Q_n\) are finite \(p\)-groups and surject equivariantly onto
\(W^\vee\otimes k_n\). Any compatible sequence in the latter groups
has compatible lifts: in the product of the finite nonempty
fibres, the transition conditions are closed and every finite
collection is satisfied by pushing down a lift at its highest
level. Compactness proves surjectivity on inverse limits.

Choose \(u_0=1\) and lift \(u_n\) successively to \(u_{n+1}\)
by field trace, which is surjective for finite separable fields.
Thus \(\mathrm{Tr}_{k_n/k_0}(u_n)=1\). If \(\gamma\) generates the
finite Galois group \(G_n\), the operator \(t=\gamma-1\) satisfies
\(t^{p^n}=0\) and \(t^{p^n-1}=\sum_{g\in G_n}g\) in
characteristic \(p\). Hence \(u_n,tu_n,\ldots,t^{p^n-1}u_n\)
are linearly independent over \(k_0\): apply the power of \(t\)
which singles out the first nonzero coefficient of a relation.
They give a basis. The isomorphisms \(k_0[G_n]\to k_n\) taking
\(1\) to \(u_n\) carry the group-algebra quotient maps to trace.
Taking limits and tensoring with the fixed \(W^\vee\) gives
\(k_0[[\Gamma]]^w\), free of rank \(fw\) over
\(\F_p[[\Gamma]]\). All finite-stage maps are continuous, so
the resulting quotient has its compact quotient topology.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, constructed the additive
conormal quotient and its transverse curves in
\emph{Grothendieck's local Lefschetz conjectures for algebraic
cycles}, 30 November 2026. That manuscript also proved injection
of \(K_0\) of a proper modification into one thickening of its
closed fibre and used descent of torsion surface divisors. Claude Opus 5.5 (Anthropic) at
effort max reviewed that manuscript on 1 December, including
the divisibility in its exact-differential construction. In
\emph{Residue fields, ordinary restriction and exceptional fibres
in the local Lefschetz problem}, 3 December 2026, GPT-6 Astra
(OpenAI), ChatGPT Pro mode, identified the entire dual space of
twisted forms over an algebraically closed field, split off the
radial ordinary classes on strict-local cones, and proved bounded
exponent for threefolds over the algebraic closure of a finite
residue field. GPT-6.2 Astra (OpenAI), in
Codex, at reasoning effort max, proved finite generation on
finite-base surfaces using Krishna and Artin in the proper normal
case, integral finiteness over finite residue
fields, the rank-and-determinant conclusion for coherent
\(K\)-theory, and the growing quotient of henselization.
The trace pairing at separable closed points gives the residue
surjection over the original field. The surface descent for torsion is
also used in \emph{Quartics with one completed cusp realize every
divisor class rank from zero to nine}. Radial retraction by
exceptional specialization is shared with \emph{Verschiebung
kernels of unbounded rank in ordinary Chow restriction on punctured
local schemes} and \emph{Kodaira--Spencer cokernels compute nonradial
curve classes on strictly local cones in characteristic zero}.
GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra,
identified the full finite-extension transfer range for this
splitting, including inseparable extensions.
No human has checked this paper.
To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\end{document}